\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[margin=27mm,top=27mm,bottom=29mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,mathtools,amssymb}
\usepackage{enumitem,xcolor}
\definecolor{ink}{HTML}{183959}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={A proof of the sharp four exponentials conjecture: Strong exponential tests and single-valued polylogarithms},
pdfauthor={Adam Henriksson}]{hyperref}
\usepackage{bookmark}
\setlist{itemsep=1.5pt,topsep=3pt,parsep=1pt,leftmargin=2em}
\setlist[enumerate]{label=\textup{(\roman*)}}
\setlist[itemize]{label=\textbullet}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\e}{\mathrm e}
\newcommand{\Q}{\mathbb Q}
\newcommand{\K}{\overline{\Q}}
\newcommand{\A}{\mathbb A}
\newcommand{\G}{\mathbb G}
\newcommand{\cB}{\mathcal B}
\newcommand{\cP}{\mathcal P}
\newcommand{\cD}{\mathcal D}
\newcommand{\cN}{\mathcal N}
\newcommand{\cL}{\mathcal L}
\newcommand{\cF}{\mathcal F}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Mat}{\operatorname{Mat}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\alp}{\mathrm{alg}}
\newtheorem{thm}{Theorem}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\cE}{\mathcal E}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cl}{\operatorname{Loc}}
\newcommand{\tr}{^{\mathsf t}}
\newcommand{\rev}{25d68c071b4859f800ddbe07a3d51f37830104d2}
\newcommand{\oaiurl}{https://github.com/openai/math}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\opaper}[2]{\href{\oaiurl/blob/\rev/preprints/#1-December-11-2026/paper.pdf}{#2}}
\makeatletter
\renewcommand{\@settitle}{%
  \begin{center}
    \baselineskip=22pt
    {\normalfont\fontsize{16}{22}\selectfont\bfseries\@title}\\
    {\normalfont\fontsize{12}{16}\selectfont\papersubtitle}\par
  \end{center}%
  \vspace{8pt}%
}
\renewcommand{\@setauthors}{%
  \begin{center}
    \normalfont\normalsize\authors
  \end{center}%
}
\makeatother
\begin{document}
\title[The sharp four exponentials conjecture]{A proof of the sharp four exponentials conjecture}
\newcommand{\papersubtitle}{Strong exponential tests and single-valued polylogarithms}
\author{Adam Henriksson}
\date{25 December 2026}
\begin{abstract}\small
Let $x_1,x_2$ and $y_1,y_2$ be two pairs of complex numbers, each
linearly independent over $\Q$. Suppose all four $\exp(x_i y_j-\beta_{ij})$
are algebraic. We prove that $x_i y_j=\beta_{ij}$ for all $i,j$ if
the shifts are algebraic over the field generated by normalized
smooth projective periods and single-valued classical polylogarithms
at algebraic arguments. This includes the sharp four exponentials
conjecture. We construct a larger field $K_8$ containing all convergent
multiple zeta values. For shifts in $F$, where $\Q\subsetneq F\subseteq K_8$,
the matrix $(x_i y_j-\beta_{ij})$ is of the form $2\pi i A$ with $A$
rational. If $2\pi i$ has degree one over $F$, every $A$
occurs. In degree two precisely the zero matrix and the invertible
matrices occur, and in higher degree only zero occurs.
We also prove joint algebraic independence of $\Li_n(\pm i/p)$ for
odd primes $p$ and $n\ge2$ over a field containing smooth projective
periods, logarithms of algebraic numbers and cyclotomic polylogarithms.
We construct a family of continuum many maximal proper algebraically
closed subfields of $\C$ on which the sharp four exponentials
assertion holds and the strong one fails. The two tests correspond to sum-free
and Sidon conditions on the exponents. We give generators for
arbitrary intersections of these fields. We present a computer-assisted proof. The main exponential tests
have been verified in Lean. The results have not been independently
reviewed.
\end{abstract}
\maketitle
\markboth{The sharp four exponentials conjecture}{The sharp four exponentials conjecture}

\section{Introduction}\label{sec:intro}

The four exponentials conjecture states that at least one of the
four numbers $\exp(x_i y_j)$ is transcendental if $x_1,x_2$ are
linearly independent over $\Q$ and so are $y_1,y_2$.
Waldschmidt's sharp form \cite[\S1.1]{W} allows us to subtract an
algebraic number $\beta_{ij}$ from each product. If all four
$\exp(x_i y_j-\beta_{ij})$ are algebraic, then $x_i y_j=\beta_{ij}$
for all $i,j$. Taking the shifts equal to zero gives the ordinary
conjecture, since none of the products is zero.

OpenAI \cite[Corollary 1.3]{S} proved the ordinary and the strong
four exponentials conjectures, as well as the algebraic independence
of rationally independent logarithms of algebraic numbers.
The sharp form for algebraic shifts follows from the latter result
by the determinant argument in Section~\ref{sec:sharp}.
We consider what happens when the shifts are allowed to be
transcendental.

Put $\tau=2\pi i$. For example, take $(x_1,x_2)=(1,\tau)$ and
$(y_1,y_2)=(\tau,1)$. Then
\[
  \begin{pmatrix}\tau&1\\ \tau^2&\tau\end{pmatrix}
  -\begin{pmatrix}0&1\\ \tau^2&0\end{pmatrix}=\tau I_2.
\]
Thus $x_i y_j=\beta_{ij}$ can fail for shifts in $\Q(\tau^2)$
even when all four exponentials equal $1$. For shifts in $\Q(\tau^3)$
equality still holds, as we shall see by considering a determinant
of degree at most two in $\tau$.

There is another reason to vary the field. Over $k=\K$
both the sharp and the strong tests hold. In Section~\ref{sec:fields}
we construct fields for which the two tests have different answers.
For the odd positive integers the distinction comes from two
facts. A sum of two odd integers is even, but such a sum need
not determine its summands, as $1+5=3+3$ shows.

\subsection{The fields of shifts}
For $z\in k\setminus\{0,1\}$ and $n\ge2$ put
\begin{equation}\label{zag}
 D_n(z)=\mathcal R_n\sum_{a=0}^{n-1}
 \frac{B_a}{a!}(2\log|z|)^a\Li_{n-a}(z),\qquad
 \mathcal R_n=\begin{cases}\re&n\text{ odd},\\ \im&n\text{ even}.\end{cases}
\end{equation}
Here $t/(\e^t-1)=\sum_{a\ge0}B_a t^a/a!$. We continue all the
polylogarithms in the sum along the same path from the tangential
base point $(0,1)$. Our $D_n$ is Zagier's $P_n$ \cite[\S7, (33)]{Zag}.
In particular $D_2$ is the Bloch--Wigner dilogarithm. We check the
independence of the path in Section~\ref{sec:single}. Let $\cD$ be
the set of all values in \eqref{zag}.

All varieties are defined over $k$. By a period of degree $j$ we mean
an entry of the de Rham to Betti comparison on $H^j$, with respect to
a de Rham basis over $k$ and a Betti basis over $\Q$. Fix a square
root $u$ of $\tau$. We use the following two fields over $k$.
\begin{itemize}
\item $\cP$ is generated by all periods of smooth projective varieties
and all periods of smooth quasi-projective curves of pure dimension one.
\item $\cN$ is generated by $p/u^j$ for each degree-$j$ period $p$
of a smooth projective variety. Either choice of $u$ gives the same field.
\end{itemize}
For $K\subseteq\C$ write $K^{\alp}$ for the field of complex numbers
algebraic over $K$. Put
\[
  \cF=\cP(\cD)^{\alp},\qquad \cF_0=\cN(\cD)^{\alp}.
\]
Integrating $dt/t$ around the unit circle in $\G_m$ gives
$\tau\in\cP$. Thus $u$ is algebraic over $\cP$, and
$\cF_0\subseteq\cF$. The reason for dividing by $u^j$ is that
$\tau$ is transcendental over $\cF_0$, whereas it belongs to $\cF$.

\section{Sharp four exponentials}\label{sec:sharp}
For a subfield $F$ of $\C$, let $\cE(F)$ be the set of matrices
\[
 M=xy\tr-\beta,\qquad
 x,y\in\C^2,\quad \beta\in\Mat_2(F),\quad
 \exp(M_{ij})\in k\quad(1\le i,j\le2),
\]
where $x_1,x_2$ are linearly independent over $\Q$ and so are
$y_1,y_2$. Here $x$ and $y$ are column vectors. We allow both pairs
and the four shifts to vary.

\begin{thm}\label{sharp}
For $\Q\subsetneq F\subseteq\cF$, put $d_F=[F(\tau):F]$, allowing
infinite degree. Then
\begin{equation}\label{cases}
 \cE(F)=
 \begin{cases}
    \tau\Mat_2(\Q) & d_F=1,\\
    \{0\}\cup\tau\GL_2(\Q) & d_F=2,\\
    \{0\} & d_F>2.
 \end{cases}
\end{equation}
In particular $\cE(\cF_0)=\{0\}$. This includes the case of
algebraic shifts.
\end{thm}
For $F=\Q$ we have $\cE(F)=\varnothing$. In all three cases of \eqref{cases}
all four exponentials are roots of unity. Every positive integer $m$
occurs as $d_F$, for example with $F=\cF_0(\tau^m)$.

The shifts for $\cF_0$ may include Catalan's constant $D_2(i)$,
$\zeta(3)=-4D_3(-1)/3$ and, more generally, $L(n,\chi)$ for any
primitive Dirichlet character of positive conductor with $n\ge2$ and
$\chi(-1)=(-1)^{n-1}$. These can be used in any of the four positions.
We give the calculation in Section~\ref{sec:series}.
Theorem~\ref{extension} allows us to adjoin all convergent multiple
zeta values to $\cF$ and take the algebraic closure again.

\subsection{The independence result}
Let $\Lambda=\{v\in\C:\exp(v)\in k^\times\}$. This is a vector
space over $\Q$. Choose a family $\cL$ in $\Lambda$ whose images form
a basis of $\Lambda/\Q\tau$. For each $n\ge2$ choose from the values
$D_n(z)$ a basis $\cB_n$ of their rational span. We regard values
of different weights as having different indices.

\begin{thm}\label{period}
The family consisting of $\cL$ and all $\cB_n$, $n\ge2$, is
algebraically independent over $\cP$. With $\tau$ adjoined to this
family it is algebraically independent over $\cN$.
\end{thm}
It follows that the ideal of polynomial relations among the $D_n(z)$
over $\cP(\cL)$ is generated by the rational linear relations between
values of the same weight. We include the argument with a separate
variable for each pair $(n,z)$ in Section~\ref{sec:period}.

For Theorem~\ref{sharp} we need only the independence of the logarithms
over $\cF$ and the transcendence of $\tau$ over $\cF_0$.
Roy \cite[p.~58]{Roy} gives the rank-one formulation of the
ordinary conjecture. As in \cite[proof of Corollary 1.3]{S}
and \cite{H1}, we write the products as affine linear forms
in logarithms. We use both nonconstant coefficients of the determinant
to distinguish the three cases.

\begin{proof}[Proof of Theorem~\ref{sharp} from Theorem~\ref{period}]
Let $K$ contain $F$ and $\tau$, and suppose that $\cL$ is
algebraically independent over $K$. We may take $K=\cF$, by
Theorem~\ref{period}, since $\cP(\bigcup_{n\ge2}\cB_n)=\cP(\cD)$
and algebraic extension of the coefficient field preserves
algebraic independence.

We first record an observation which we shall also use in
Section~\ref{sec:affine}. Let $E$ be a subfield of $\C$ and suppose
that each pair is independent over $E$. If $A\in\Mat_2(E)$ and
\[
    \det(xy\tr+tA)=0\qquad(t=0,1,-1),
\]
then the determinant, as a polynomial of degree at most two in $t$,
vanishes identically. Its quadratic coefficient is $\det A$. If
$A\ne0$, we may therefore write $A=ab\tr$ with $a,b\in E^2$ nonzero.
The linear coefficient is then $\det[x,a]\det[y,b]$. Neither factor
vanishes, by the independence of the two pairs. Hence $A=0$.

Let $M=xy\tr-\beta\in\cE(F)$. Its entries belong to $\Lambda$.
Choose a $\Q$-linear form $f:\Lambda\to\Q$ with $f(\tau)=0$ and put
$A_f=(f(M_{ij}))$. Each entry of $\beta+M$ is an affine polynomial
over $K$ in finitely many members of $\cL$. The determinant vanishes
at these numbers, so by algebraic independence it is the zero
polynomial. Replacing each $v\in\cL$ which occurs by $v+t f(v)$ gives
$\det(xy\tr+tA_f)=0$. Our observation with $E=\Q$ gives $A_f=0$.
As the linear forms on $\Lambda/\Q\tau$ separate points, we have
$M=\tau A$ for some $A\in\Mat_2(\Q)$.

Now $q(T)=\det(\beta+TA)$ belongs to $F[T]$ and $q(\tau)=0$.
If $q$ is identically zero, apply the observation to $q(\tau+t)$
to get $A=0$. Otherwise $\deg q\le2$. Thus $d_F>2$ forces $A=0$.
If $d_F=2$ and $A\ne0$, the degree of $q$ must be two, so its
leading coefficient $\det A$ is nonzero.

It remains to show that all the indicated matrices occur.
When $d_F=2$, write $\tau^2+b\tau+c=0$ with $b,c\in F$. Then
\begin{equation}\label{quad}
 \begin{pmatrix}1\\\tau+b\end{pmatrix}(\tau,1)
  =\begin{pmatrix}\tau&1\\-c&\tau+b\end{pmatrix}
  =\begin{pmatrix}0&1\\-c&b\end{pmatrix}+\tau I_2.
\end{equation}
Since $\tau\notin F$, both pairs are independent over $\Q$.
Left multiplication by $A\in\GL_2(\Q)$ preserves this independence
and gives the difference $\tau A$.
For $d_F=1$, use $x=y=(1,\tau)\tr$ and $\beta=xy\tr-\tau A$ for
arbitrary rational $A$. All such exponentials are roots of unity.
To obtain zero take $x=y=(1,a)\tr$ with $a\in F\setminus\Q$ and
$\beta=xy\tr$.

By Theorem~\ref{period}, $\tau$ is transcendental over $\cF_0$,
so $\cE(\cF_0)=\{0\}$. In particular any matrix in $\cE(\Q)$ would
be zero. But then $x_2/x_1=(x_2y_1)/(x_1y_1)\in\Q$, contrary to
independence.

For $m\ge1$, the polynomial $T^m-Z$ is irreducible in $\cF_0[Z,T]$,
as one sees by viewing it as linear in $Z$ with unit leading
coefficient. By Gauss's lemma it is irreducible over $\cF_0(Z)$
as a polynomial in $T$. Since $\tau^m$ is transcendental, substituting
$Z=\tau^m$ identifies this field with $\cF_0(\tau^m)$. Thus $\tau$
has degree $m$ over $\cF_0(\tau^m)$. The same polynomial is
irreducible over the smaller field $\Q(\tau^m)$, proving in
particular the claim about $\Q(\tau^3)$ in the introduction.
\end{proof}

For shifts algebraic over $k(\tau)$ the first part of the proof
requires only \cite[Corollary 1.3]{S}. Indeed, $\{\tau\}$ together
with $\cL$ is rationally independent, so this corollary gives its
algebraic independence over $k$. Hence $\cL$ is algebraically
independent over $k(\tau)^{\alp}$ and we can take this field for $K$.
For $F=k$ we also have $d_F>2$. To allow shifts in $\cF$ we shall
prove Theorem~\ref{period}.

\section{The comparison group and the polylogarithm matrix}\label{sec:geometry}

A polynomial relation over $\cP$ involves only finitely many
periods in its coefficients. We can therefore take the direct sum
of the systems giving these periods and the path systems giving
the polylogarithms in the relation. This will allow us to vary a
polylogarithm while keeping the coefficients fixed.

\subsection{Comparison}
We recall the conventions and the results we use from OpenAI
\cite{O,Lean}. A system $X$ has a rational Betti basis, a de Rham
basis over $k$, a comparison matrix $P_X$ from Betti to de Rham
and operators $T_X(t)$ on the Betti side, $t\in(\C^\times)^2$,
given by the Hodge splitting. Thus the usual period matrix of
Section~\ref{sec:intro} is $P_X^{-1}$. Its entries occur in the
comparison matrix $(P_X^{-1})\tr$ of the dual system.

Let $G_X$ be the smallest algebraic subgroup of $\GL$ defined over
$\Q$ containing the Hodge operators and the matrices
\[
             P_X^{-1}\sigma(P_X),\qquad \sigma\in\operatorname{Aut}(\C/k).
\]
We also write $G_X$ for its complex points. On a direct sum each
Hodge operator uses the same $t$ on every summand, and likewise
each matrix in the display uses a single $\sigma$.
The geometric systems are obtained from the framed cohomology of
the geometric diagrams over $\Q$ of \cite{Lean} by taking direct
sums, tensor products, duals, subquotients and the unit. This
includes the cohomology systems over $k$ used in Section~\ref{sec:intro}.
A morphism has a rational matrix in the Betti bases and a matrix
over $k$ in the de Rham bases, and intertwines the operators and
the comparisons.

For a field $F\subseteq\C$, denote by $\cl_F(P)$ the set of invertible
matrices satisfying all the polynomial relations over $F$ satisfied
by the entries of $P$ and $P^{-1}$. OpenAI's geometric genericity
theorem \cite{Lean} gives, for any geometric $X$,
\begin{equation}\label{generic}
                       \cl_k(P_X)=P_X G_X .
\end{equation}
In particular, if a polynomial $f$ over $k$ vanishes at $P_X^{-1}$,
it vanishes at $bP_X^{-1}$ for every $b\in G_X$. To see this,
take $P_Xb^{-1}$ in \eqref{generic} and invert. This is the direction
of the orbit bound in \cite[Theorem 7.3]{O}, where the group is
defined using the $2$-adic representation.

We also use the arithmetic comparison theorem of \cite{Lean}.
In the Betti coordinates and with the embeddings of the $\ell$-adic
coefficient fields into $\C$ used there, the identity component of
the Zariski closure of the Galois image of a geometric arithmetic
system over a number field is the Mumford--Tate group, for every
prime $\ell$. The Mumford--Tate group is the rational algebraic
group generated by the Hodge operators. By comparison it coincides
with $G_X$ for the Hodge realization $X$ of this system. These
identifications persist under finite extension of the number field.

\subsection{The path matrix}\label{sec:path}
We shall use triangular systems whose basis vectors have degrees
$d_j$ and weights $-2d_j$. Put $H(t)=\diag(t^{d_j})$. The
comparison matrix $P$ has diagonal $\tau^{d_j}$, and $P_{ij}=0$
for $i\ne j$ unless $d_i>d_j$. Among the Hodge operators are
$P^{-1}H(t)P$ for all $t\ne0$. We say that a matrix has
\emph{grade} $a$ if its entries vanish outside $d_i-d_j=a$.
We write $[A]_a$ for this part of $A$. Grades add under
multiplication.

For $z\in k\setminus\{0,1\}$ let $U$ be the series of iterated
integrals on $\A^1\setminus\{0,1\}$ from $(0,1)$ to $(z,1)$. The
second coordinate gives the tangent direction. Write $U[w]$ for the coefficient of a word $w$
in the letters $0,1$ corresponding to $dt/t$, $dt/(t-1)$. In the
convention of \cite{Lean} we have
\[
 B=U[0],\qquad \e^B=z,\qquad
 \Li_m(U)=-U[0^{m-1}1]\quad(m\ge1).
\]
For $n\ge1$ put $L=(\Li_1(U),\ldots,\Li_n(U))$. Let $J$ have ones
on the first superdiagonal of an $n$ by $n$ matrix and zeros elsewhere.
The quotient in degrees $0,\ldots,n$ has matrix
\begin{equation}\label{matrix}
 P_U\tr=\diag(1,\tau,\ldots,\tau^n)
           \begin{pmatrix}1&L\\0&\exp(BJ)\end{pmatrix}.
\end{equation}
The transpose is convenient here since it puts the polylogarithms
in the first row. In these coordinates the action $P\mapsto Pb$
is $P\tr\mapsto b\tr P\tr$. Formula \eqref{matrix} gives the
classical polylogarithm matrix as in Dupont and Fres\'an \cite[(1.2)]{DF},
who also describe Deligne's interpretation of the variation.
We give the quotient map since we shall need it again to check
independence of the path.

Truncate at length $n$. Let $\Phi$ be the regularized straight path
series from $(0,1)$ to $(1,-1)$, and write $X_0,X_1$ for the letters.
Use the normalized loop generators $g_0=X_0$ and
$g_1=\Phi^{-1}X_1\Phi$. For $w=b_1\cdots b_j$ the column
$\tau^j U g_{b_1}\cdots g_{b_j}$ belongs to the rational Betti
structure of the path system. Its leading word is $\tau^j w$.
Thus the columns form a Betti frame.

Keep the coefficient of the empty word and the negatives of the
coefficients of $0^{m-1}1$, $1\le m\le n$. The column indexed by the
empty word gives $(1,L)\tr$. Every word of $g_1$ beyond its leading
term contains at least two ones, since neither $\Phi$ nor $\Phi^{-1}$
has a term indexed by a nonempty string of zeros. Thus among words of
length $j>0$ only $w=0^{j-1}1$ contributes. Its column projects to
the negative of column $j$ of $P_U$, since the shuffle identity gives
$U[0^{m-j}]=B^{m-j}/(m-j)!$ for $m\ge j$. The projection preserves
degrees, is onto and has rational matrix in the Betti bases.
By OpenAI's theorem on paths \cite{Lean} and closure under quotients,
we obtain a mixed Tate system, hence a geometric system.

\subsection{A common field of definition}
For a finite collection of these matrices one can choose the number
field once, independently of the prime $\ell$.

\begin{lemma}\label{density}
Take any finite list of blocks \eqref{matrix}, with arbitrary lengths
and paths, and the Tate line. Their direct sum $X$ has a geometric
arithmetic model over one number field with the given Hodge realization.
At every prime $\ell$ and after every finite extension of this field,
the Galois image has closure $G_X$, both over $\C$ and for the relation
locus over the embedded $\ell$-adic field.
\end{lemma}

\begin{proof}
The direct sum is geometric. By the lifting result of \cite{Lean}
it is a subquotient of the Hodge realization of a geometric arithmetic
system $Y$ over $\Q$. Let $L$ be the component field of $Y$.
An element of $\operatorname{Gal}(k/\Q)$ fixes $L$ pointwise if and
only if its $\ell$-adic image lies in the identity component of the
monodromy group. By comparison $L$ is a number field independent
of $\ell$. Adjoin to $L$ the entries of the two de Rham maps defining
the subquotient. Over this finite extension the arithmetic operators
belong to the Mumford--Tate group of $Y$. They act on the subobject and its
quotient by the rational representations defining them. The two
maps intertwine these actions, giving the required model of $X$.

Pass to the component field of this model. The comparison theorem
gives continuity and the two closure equalities. A further finite
extension can only decrease the group, and the group still contains
the same Mumford--Tate group. Hence both equalities persist.
\end{proof}

\section{Derivations and the coefficient field}\label{sec:derivations}
All derivations below are field derivations $\C\to\C$ over $\Q$. They
kill $k$ and need not be continuous. For a geometric system $X$ and a
derivation $D$ write $P=P_X$ and put
\begin{equation}\label{velocity}
 B_X(D)=P^{-1}D(P),\qquad A_X(D)=D(P)P^{-1}=P B_X(D)P^{-1}.
\end{equation}
We call these the Betti and de Rham velocities of $D$ on $X$.
They are the coordinates of the same tangent vector and vanish
precisely when $D$ kills every entry of $P$.

To prescribe derivatives on several systems we must respect the
relations between their entries. We do this by taking direct sums.
We recall three consequences of geometric genericity and the weight
action \cite{Lean}.
\begin{enumerate}
\item $B_X(D)\in\Lie G_X$. Conversely, each element of $\Lie G_X$
occurs. More generally, suppose that a collection of systems is
closed under direct sums and that we choose $B_X\in\Lie G_X$
with $B_{X\oplus Y}=B_X\oplus B_Y$. One derivation then realizes
all the $B_X$.
\item Applying a fixed $\Q$-linear map $\C\to\C$ entrywise to the
Betti velocities of one derivation gives the Betti velocities of
another derivation on all geometric systems.
\item One can project a simultaneous velocity to a single weight
shift $w$. On triangular systems, projection to $w=-2a$ gives
$[A_X(D)]_a$ in de Rham coordinates. On any system whose weights
lie in $[b,b+s]$, the projected velocity vanishes for $w<-s$.
\end{enumerate}
For (i), differentiation of the equations of \eqref{generic} at
$P$ gives the tangent space $P\Lie G_X$. Conversely, if $B\in\Lie G_X$,
the assignment $D(P)=PB$ annihilates the differentials of all
relations. It therefore defines a derivation on the field of entries,
which extends to $\C$ in characteristic zero. In the simultaneous
assertion each finite set of prescriptions is consistent by taking
a direct sum. They thus define a linear map on the span of the
corresponding differentials in $\Omega^1_{\C/k}$. Extending this
map to the whole space gives the required derivation.

For (ii), the linear equations defining the Betti Lie algebra are
rational, also on every direct sum. Applying the same rational linear
map to all entries preserves these equations, and we can use (i).
For (iii), decompose under the weight action, which preserves the Lie
algebra. An operator of shift $w$ sends weight $j$ to weight $j+w$.
If all weights lie in an interval of width $s$ and $w<-s$, there is
no pair of weights which permits a nonzero entry.

\subsection{The periods in the coefficient field}
For a smooth projective variety, a period of degree $j$ occurs on
the dual of a pure system of weight $j$, hence on a system of
weight $-j$. For a smooth quasi-projective curve the weights of
$H^j$ lie in $[j,j+1]$. We recall the argument for the latter bound.
The purity, strictness and smooth weight bounds used here are those
of Deligne \cite[Theorem 2.3.5 and Corollary 3.2.15]{Del}.

For smooth varieties the weights of $H^j$ lie between $j$ and $2j$.
This suffices for $j=0,1$. For $j>1$ on a curve we use induction on
$j$ and on the number of affine opens in a cover. A smooth affine curve
has vanishing cohomology in degrees above one, the curve case of
the theorem of Andreotti and Frankel \cite[\S2]{AF}. If $U$ is the union
already considered and $V$ is the next affine open, excision gives
an injection
\[
           H^j(U\cup V,U)\longrightarrow H^j(V,V\cap U).
\]
Since $H^j(V)=0$, the target is a quotient of $H^{j-1}(V\cap U)$.
By induction its weights are at most $j$. Strictness and the exact
sequence of the pair $(U\cup V,U)$ give the upper bound $j+1$ for
$U\cup V$. Dualizing does not change the width of the weight interval.

Consequently any projection in (iii) to shift $-2a$, $a\ge1$,
kills $\cP$, including $\tau$. The fact that the width is at most
one for the curves is needed already for $a=1$.

\subsection{Relations over the period field}
Passing from $k$ to a field containing $\tau$ fixes the diagonal of
each of the path matrices. The next lemma says that adjoining the
remaining periods in $\cP$ imposes no further restriction.

\begin{lemma}\label{lift}
Let $X$ be the sum of Lemma~\ref{density}, with comparison matrix $P$.
For any $k(\tau)\subseteq F\subseteq\cP$,
\begin{equation}\label{orbit}
       \cl_F(P)=\{Pb:b\in G_X,\ b\text{ unipotent}\}.
\end{equation}
In particular the equality holds over the full field $\cP$.
\end{lemma}

\begin{proof}
Every point of the left side has the form $Pb$ by \eqref{generic}.
The diagonal entries and forced zeros of $P$ are defined over $F$,
so $b$ is the identity on the graded pieces. Thus $b-I$ has positive
grades only and is nilpotent.

Conversely, let $b\in G_X$ be unipotent. The generators of $G_X$
preserve the triangular pattern and act diagonally on each graded
piece. These conditions are Zariski closed and defined over $\Q$,
so they hold on $G_X$. As $b$ is unipotent, all its diagonal entries
are one. Thus $N=\log b$ belongs to $\Lie G_X$ and has only positive
grades.

Take $D$ with $B_X(D)=N$. Then $A_X(D)=PNP^{-1}$ also has only
positive grades. Sum the projections to shifts $-2a$ for the finitely
many positive degree differences $a$ in $X$. The resulting derivation
$E$ still has $B_X(E)=N$, and $E(\cP)=0$. For any geometric $Y$ with
entries in $\cP$ the Betti velocity on $X\oplus Y$ is therefore
$N\oplus0$. Exponentiating this nilpotent Lie element gives
$b\oplus I$ in the group of the direct sum. By \eqref{generic},
\[
         (Pb)\oplus P_Y\ \in\ \cl_k(P\oplus P_Y).
\]
Each polynomial over $\cP$ uses only finitely many coefficients.
Represent them as fractions in finitely many generating periods and
take the corresponding dual systems for $Y$. Clear a common nonzero
denominator. The joint locus preserves the resulting relation and
the denominator stays fixed. This proves inclusion over $\cP$,
hence over $F$.
\end{proof}

For the upper triangular display \eqref{matrix}, any polynomial over
$\cP$ vanishing on $P\tr$ therefore vanishes on $b\tr P\tr$.
On $P^{-1}$ the corresponding action is left multiplication by $b$,
using $b^{-1}$ in \eqref{orbit}.

Lemmas~\ref{density} and~\ref{lift} concern the comparison group
of the systems just constructed. We make no identification with
a separately defined motivic group and need no general assertion
on the integral \'etale realization of motivic extensions.
For the independence assertion we shall use the derivations
themselves, so that we can treat all the arguments at once.

\section{The single-valued polylogarithms}\label{sec:single}

Beilinson and Deligne \cite[\S1.5]{BD} express the single-valued
polylogarithms as entries of the logarithm of a unipotent matrix.
We use this calculation to construct a derivation. We give the
details since both the factor two and the sign of the first column
will enter the proof. For a related calculation with the normalized
period matrix see Goncharov \cite[Proposition 2.14]{Gon}.
The dilogarithm case is used in \cite[\S2]{H2} and the general
coefficient in \cite[\S6]{H3}.

For a triangular $P$ put $S=H(-1)$ and $P^\ast=S\overline P$.
Here the star denotes signed complex conjugation. Since
$\bar\tau=-\tau$, $P^\ast$ has the same diagonal as $P$. Put
\[
 V(P)=P(P^\ast)^{-1}=P\overline P^{-1}S,\qquad
 R(P)=\log V(P).
\]
The matrix $V(P)-I$ has positive grades only. Thus $R(P)$ is a finite
nilpotent logarithm. Since $(P^\ast)^\ast=P$, we have
$V(P^\ast)=V(P)^{-1}$ and $R(P^\ast)=-R(P)$.

\subsection{A derivation associated with the logarithm}
We first show that $R(P)$ is a possible de Rham velocity.
Both $P^{-1}H(t)P$ and $\overline P^{-1}H(t)\overline P$ belong to
$G_X$ for $t\ne0$, the second by rationality and conjugation.
Multiplying the second by the inverse of the first gives
\[
        P^{-1}V(P)\bigl(H(t)V(P)^{-1}H(t)^{-1}\bigr)P\in G_X.
\]
Conjugation by $H(t)$ multiplies grade $a$ by $t^a$.
Since all nonconstant terms of $V(P)^{-1}$ have positive grade,
the factor in parentheses and its inverse extend regularly to $I$
at $t=0$. Closedness gives $P^{-1}V(P)P\in G_X$. Taking the
logarithm gives $P^{-1}R(P)P\in\Lie G_X$. This construction respects
direct sums. By Section~\ref{sec:derivations} there is therefore
one derivation $D_0$ with $A_X(D_0)=R(P)$ on all geometric
triangular systems. We also write $A_P$ when the matrix specifies
the system.

\subsection{The coefficient of weight \texorpdfstring{$n$}{n}}
Take $P=P_U$ in \eqref{matrix} with $n\ge2$. Set $T=B+\bar B=2\log|z|$,
$C=TJ$, $S_1=\diag((-1)^j)_{1\le j\le n}$ and
$\phi(t)=t/(\e^t-1)$. Since $S_1JS_1=-J$, in the upper convention
\[
 V(P)\tr=S(\overline{P\tr})^{-1}P\tr
   =\begin{pmatrix}1&L-\bar L S_1\exp(C)\\0&\exp(C)\end{pmatrix}.
\]
The nonconstant part of the top row of $R(P)\tr$ is
\[
 (L-\bar L S_1\exp(C))\phi(C)=L\phi(C)-\bar L S_1\phi(-C).
\]
Indeed the successive powers in the logarithm multiply the row by
powers of $\exp(C)-I$. In formal power series we have
\[
  \sum_{j\ge0}\frac{(-1)^j}{j+1}(\e^t-1)^j
       =\frac{\log(1+(\e^t-1))}{\e^t-1}=\phi(t),\qquad
  \e^t\phi(t)=\phi(-t).
\]
Evaluation at the nilpotent $C$ only uses finitely many coefficients.
Reading the last column, with $\eta_n=1$ for odd $n$ and $\eta_n=i$
for even $n$, yields
\begin{equation}\label{top}
 R(P)_{n0}
 =\sum_{a=0}^{n-1}\frac{B_a T^a}{a!}
    \bigl(\Li_{n-a}(U)-(-1)^n\overline{\Li_{n-a}(U)}\bigr)
 =2\eta_n D_n(z).
\end{equation}
In the notation of \cite[(1.1.3) and (1.5.1)]{BD} the first column
of $L(z)$ below the diagonal has entries $-\Li_j(z)$. Thus if
$J_0=\diag(-1,1,\ldots,1)$, their $B(z)$ is $J_0 V(P_U) J_0$.
They take the first column of $-\log(B(z)^{1/2})$, giving
$\eta_n D_n(z)$ in row $n$. This accounts for the normalization
in \eqref{top}.

To check that this does not depend on the path, let $Q$ be the full
path matrix at length $n$ and let $\pi$ denote the projection in
Section~\ref{sec:path}. In de Rham coordinates $\pi$ just takes the
specified word coefficients, with their signs, and is independent
of $U$. Its matrix $b_U$ in the Betti bases is rational. We have
$\pi Q=P_U b_U$. Conjugating this equality and using the compatibility
of $\pi$ with the degrees gives $\pi Q^\ast=P_U^\ast b_U$. Hence
\[
  \pi V(Q)=V(P_U)\pi,\qquad \pi R(Q)=R(P_U)\pi.
\]
Changing the path changes the Betti frame of $Q$ by a rational
matrix $b$. Since $(Qb)^\ast=Q^\ast b$, we have $V(Qb)=V(Q)$.
It follows that $\pi R(Q)$ is independent of the path. The
surjectivity of $\pi$ now gives the same conclusion for $R(P_U)$
and hence for \eqref{zag}.

\subsection{Conjugate arguments}
For the differentiation of $V(P)$ we shall need a geometric system
also for $P^\ast$. For each $z\ne0,1$ we can take a path series $U$
to $z$ such that $\bar U$, obtained by conjugating its coefficients,
is a path series to $\bar z$. For $\re z<1$ use the logarithmic
fundamental solution based at $0$. For $\re z\ge1$ use first the
regularized straight path from $(0,1)$ to $(1,-1)$, whose series
$\Phi$ is real, and then the solution based at $1$. These two choices
also cover the real points beyond $1$. At either real centre,
reflection preserves the normalized analytic factor by uniqueness
for the logarithmic differential equation. Taking conjugate endpoint
logarithms gives the required paths. It follows from \eqref{zag}
and path independence that
\begin{equation}\label{parity}
                 D_n(\bar z)=(-1)^{n-1}D_n(z).
\end{equation}
The powers of $\tau$ in \eqref{matrix} give
$\overline{P_U}=P_{\bar U}S$, so $P_U^\ast=S P_{\bar U} S$.
Both changes of basis are rational. Thus for each algebraic
argument we can take $P$ and $P^\ast$ both geometric.

\subsection{Prescribing derivatives in one grade}\label{sec:grade}
Let $a\ge1$ and let $\psi:\C\to\C$ be $\Q$-linear. We claim that
there is one derivation $E$ of weight shift $-2a$ with
\begin{equation}\label{sep}
                    A_X(E)=\psi\bigl([R(P)]_a\bigr)
\end{equation}
on every geometric triangular $P$, where $\psi$ is applied entry
by entry. We must account for the change of basis since the rational
linear operation of Section~\ref{sec:derivations} applies in Betti
coordinates.

Project $D_0$ to shift $-2a$. In de Rham coordinates its velocity
is $[R(P)]_a$. In Betti coordinates $P^{-1}[R(P)]_aP$ has grades
at least $a$, and its grade $a$ part is $\tau^{-a}[R(P)]_a$,
as only the diagonals of $P^{-1}$ and $P$ contribute. Apply the
rational linear operation in Betti coordinates with
\[
                    v\longmapsto \tau^{-a}\psi(\tau^a v),
\]
which preserves the vanishing in grades below $a$. Changing back to
de Rham coordinates multiplies the grade $a$ part by $\tau^a$.
A second projection to shift $-2a$ gives \eqref{sep}.

The following consequence allows arbitrary paths at the two
conjugate arguments.

\begin{lemma}\label{pair}
Fix $n\ge2$ and a rationally independent family $(D_n(z_i))_{i\in I}$.
For arbitrary paths $U_i$ to $z_i$ and $W_i$ to $\bar z_i$, and arbitrary
$y_i\in\Q$, there is one derivation $E$ fixing $\cP$ with rational
de Rham velocities of grade $n$ on all geometric triangular systems,
such that on the length-$n$ blocks
\[
             A_{U_i}(E)_{n0}-(-1)^n A_{W_i}(E)_{n0}=y_i
             \qquad(i\in I).
\]
Here subscripts on $A$ specify the corresponding system. The Betti
velocities are Lie elements also on every geometric direct sum.
\end{lemma}

\begin{proof}
By \eqref{top} and \eqref{parity}, the corresponding difference
of entries of $R$ is
\[
  2\eta_n D_n(z_i)-(-1)^n 2\eta_n D_n(\bar z_i)=4\eta_n D_n(z_i).
\]
These numbers are rationally independent. Extend the assignment
$4\eta_n D_n(z_i)\mapsto y_i$ to a rational linear map
$\C\to\Q$ and apply \eqref{sep}. The weight bound of
Section~\ref{sec:derivations} shows that $E$ kills $\cP$.
Using one derivation for all the systems gives the assertion about
direct sums.
\end{proof}

\section{Proof of Theorem \texorpdfstring{\ref{period}}{2} and some special values}\label{sec:period}

We first recall the criterion we shall use for algebraic independence.
Suppose numbers $x_i$ carry nonnegative integer weights $w_i$.
If for each $i$ there is a derivation killing the base field and all
$x_j$ with $w_j\le w_i$, $j\ne i$, but moving $x_i$, then the
indexed family is algebraically independent. Otherwise take a minimal
finite dependent subfamily and an index of maximal weight in it.
That entry is algebraic over the field of the others. In characteristic
zero any derivation killing this field must kill the entry, a
contradiction. The argument works with infinitely many indices per
weight.

There are two steps. We first vary the logarithms, keeping $\cP$
fixed. We then vary a basis value of weight $n\ge2$ while fixing the
logarithms, $\cP$ and the remaining basis values of weight at most $n$.
For the second step let $K_{\le2}$ be the field over $k$ generated
by the entries of $P_X$ for all geometric $X$ whose weights lie
in an interval of width at most two. The interval may vary with the system.
By Section~\ref{sec:derivations} and OpenAI's result on the Kummer
system \cite{Lean},
\[
                 \cP(\cL)\subseteq K_{\le2}.
\]
Indeed each $v\in\Lambda$ occurs in a two-step Kummer matrix with
diagonal $1,\tau$ and lower entry $v$. Its weights are $0,-2$.

\subsection{Logarithms}
The simultaneous infinitesimal weight action gives an Euler derivation
$\Delta$. In de Rham coordinates on a triangular system its velocity is
$\diag(-2d_i)$. Put $U_P=H(\tau)^{-1}P$. Then the Betti velocity
$U_P^{-1}\diag(-2d_i)U_P$ has grade-one part $-2[U_P]_1$.
For any $\Q$-linear map $f:\C\to\C$ with $f(\tau)=0$, apply the
entrywise operation $v\mapsto f(\tau v)/\tau$ to this Betti velocity
and project to weight shift $-2$. The diagonal disappears, and the
argument of \eqref{sep} gives a derivation $E_f$ fixing $\cP$ with
\begin{equation}\label{first}
           A_X(E_f)=-2 f\bigl(\tau[U_P]_1\bigr).
\end{equation}
On the Kummer matrix this means $E_f(v)=-2f(v)$ for every
$v\in\Lambda$. As $\{\tau\}$ together with $\cL$ is rationally
independent, the values on $\cL$ can be prescribed arbitrarily.
Thus $\cL$ is algebraically independent over $\cP$.

On \eqref{matrix} the consecutive lower entries of \eqref{first} are
\[
             -2f(\Li_1(U)),\quad -2f(B),\ \ldots,\ -2f(B).
\]
Since $\exp(-\Li_1(U))=1-z$, the first is $2f(\log(1-z))$.
In particular, at $z=1-\exp(v)$ for $v\in\cL$ this gives $2f(v)$,
independently of the chosen path. Such $z$ avoids $0$ and $1$.
Rational targets can be achieved with $f$ taking rational values.
We will use these adjacent entries again in Section~\ref{sec:primes}.

\subsection{The higher weights}

\begin{proof}[Completion of the proof of Theorem~\ref{period}]
Fix $n\ge2$ and apply \eqref{sep} with $a=n$. Then $E$ kills
$K_{\le2}$ because $-2n<-2$. For a geometric pair $P,P^\ast$,
differentiate $V(P)P^\ast=P$ to obtain
\begin{equation}\label{diff}
             E(V)=A_P(E)V-V A_{P^\ast}(E).
\end{equation}
Both velocities have grade $n$. As $V-I$ has positive grades,
$E((V-I)^r)$ has grades at least $n+r-1$ for $r\ge1$.
Only the linear term in the logarithm contributes through grade $n$.
Using $R(P^\ast)=-R(P)$ gives
\begin{equation}\label{twice}
 [E(R(P))]_j=
 \begin{cases}
 0&j<n,\\
 2\psi([R(P)]_n)&j=n.
 \end{cases}
\end{equation}
We computed the two velocities in \eqref{diff} separately since
a field derivation of $\C$ need not commute with complex conjugation.

For a fixed $x\in\cB_n$, prescribe $\psi(2\eta_n x)=\eta_n$ and
$\psi(2\eta_n y)=0$ for the other $y\in\cB_n$. This is possible
by rational independence. Choose the geometric pairs of
Section~\ref{sec:single}. Since $2\eta_j\in k^\times$,
\eqref{top} and \eqref{twice} give $E(x)=1$, while the derivatives
of all other basis values of weight at most $n$ vanish. The criterion
at the beginning of this section proves the algebraic independence
of the family of basis values over $K_{\le2}$. Together with the
independence of $\cL$ over $\cP$ this proves the first assertion.

For the second, put $\cN_2=k(p^2/\tau^j)$, with $p,j$ ranging over
the projective periods and their degrees in Section~\ref{sec:intro}.
The Euler derivation satisfies $\Delta(\tau)=-2\tau$ and
$\Delta(p)=-jp$ by purity on the dual system. Thus $\Delta$ kills
$\cN_2$ and does not kill $\tau$, so $\tau$ is transcendental
over $\cN_2$. As $\cN_2(\tau)\subseteq\cP$, the family of the first
assertion together with $\tau$ is algebraically independent over
$\cN_2$. Each generator $p/u^j$ has square in $\cN_2$. Extending
the coefficient field to $\cN$ therefore preserves this independence.
\end{proof}

\subsection{Polynomial relations}
Let $I$ be the ideal of $\cP(\cL)[X_{n,z}]$ generated by the
rational linear relations between the $D_n(z)$ at each fixed $n$.
Choose one argument for each basis value. Modulo $I$ every variable
is a finite rational linear combination of the chosen variables of
the same weight. In particular, if two arguments give the same
value at a given weight, the difference of the two variables lies
in $I$. If a polynomial vanishes on substitution of the $D_n(z)$,
the resulting polynomial in the chosen variables also vanishes
on substitution. It is the zero polynomial by Theorem~\ref{period}.
Hence the original polynomial belongs to $I$. The reverse inclusion
is immediate.

For example, $X_{n,\bar z}-(-1)^{n-1}X_{n,z}\in I$ by
\eqref{parity}. For even $n$ and real $z$ it follows that
$X_{n,z}\in I$. The argument does not give a list of the rational
relations in a given weight. For a fixed finite set of algebraic
arguments, \cite[Theorem B]{H3} gives an effective description
in sufficiently high weights under a mixed Tate period hypothesis.
In Lemma~\ref{pair} we need only the rational independence of the
selected numerical values.

\subsection{Special values}\label{sec:series}
To identify the numbers used in Section~\ref{sec:sharp} and
Proposition~\ref{primes}, put
\[
             S_n(z)=\sum_{m=1}^{\infty}\frac{z^m}{m^n}.
\]
We use this series for $n\ge2$ and $|z|\le1$, and also for $n=1$
when $|z|<1$. If $0<|z|\le1$ and $z\ne1$, we can choose a single
path $U$ with $\Li_n(U)=S_n(z)$ for all these weights.

We adapt OpenAI's endpoint calculation for Dirichlet values
\cite{Lean} to include weight one in the open disk. Dilate the
segment from $0$ to $1$ by $z$. In the segment coordinate
$t$, the two letters correspond to $dt/t$ and $dt/(t-1/z)$.
The depth-one word with its minus sign has derivative $z/(1-zt)$
in weight one and $S_{n-1}(tz)/t$ in weight $n>1$ on the open
segment. Expansion of the geometric series and integration from
zero give $S_n(tz)$. At $t=1$ the endpoint comparison for iterated
integrals applies, with summable majorant $1/m^n$ for $n\ge2$
and $|z|^m$ in the open disk. Restoring the initial
tangent multiplies the path series on the right by an exponential
in the letter $0$. No nonempty suffix of $0^{n-1}1$ is a string
of zeros, so this leaves all the required coefficients unchanged.

For $n\ge2$ and $z\in k\setminus\{1\}$ with $|z|=1$, all terms
in \eqref{zag} containing $\log|z|$ vanish. Thus
\begin{equation}\label{signed}
     S_n(z)-(-1)^n\overline{S_n(z)}=2\eta_n D_n(z).
\end{equation}
At $z=i$ the imaginary part of $S_2(i)$ is
$\sum_{m\ge0}(-1)^m/(2m+1)^2$, Catalan's constant.
Splitting $S_n(-1)$ into even and odd terms gives
\[
             D_n(-1)=(2^{1-n}-1)\zeta(n)
                     \qquad(n\ge3\text{ odd}).
\]
Although $D_n(1)$ was excluded in \eqref{zag}, the left side
of \eqref{signed} makes sense also at $1$. It is zero for even
$n$ and $2\zeta(n)$ for odd $n$, hence in $\cF_0$ in either case.

Let $n\ge2$ and let $\chi$ be a primitive Dirichlet character of
conductor $f>0$ with $\chi(-1)=(-1)^{n-1}$. Put $\xi=\exp(\tau/f)$ and
$c_a=f^{-1}\sum_{b\bmod f}\chi(b)\xi^{-ab}\in k$.
As in \cite{Lean}, apply Fourier inversion
$\chi(m)=\sum_{a\bmod f}c_a\xi^{am}$ at $m$ and $-m$. The parity of
$\chi$ gives
\[
  2L(n,\chi)=\sum_{a\bmod f} c_a
          \bigl(S_n(\xi^a)-(-1)^n\overline{S_n(\xi^a)}\bigr).
\]
Every term is in $\cF_0$, including the one with $\xi^a=1$.
This also covers $f=1$. Goel \cite[Theorem 1.1]{Goel} considers
the transcendence of Catalan's constant and noncritical Dirichlet values.

\section{Polylogarithms at \texorpdfstring{$i/p$ and $-i/p$}{i/p and -i/p}}\label{sec:primes}

For each $n\ge2$ we can include all the $D_n(i/p)$, $p$ an odd
prime, in $\cB_n$. In fact we can prove independence over a larger
field and treat the ordinary polylogarithms as well.

Let $K_6$ be generated over $\cP$ by $\Lambda$ and by every continuation
of every $\Li_m$ at roots of unity different from $1$, for $m\ge1$.
It contains the corresponding $D_n$ by \eqref{signed}, since the radial
series at the conjugate argument supplies the conjugate value.

\begin{prop}\label{primes}
The power series values
\[
        S_n(i/p),\quad S_n(-i/p)
             \qquad(p\text{ an odd prime},\ n\ge2)
\]
are jointly algebraically independent over $K_6$, with the sign, prime
and weight as separate indices. The family of $D_n(i/p)$ in this range
is also algebraically independent over $K_6$.
\end{prop}
The second assertion cannot include both signs, since $D_n(-i/p)=(-1)^{n-1}D_n(i/p)$ by \eqref{parity}.

\begin{proof}
Fix an odd prime $p$, a sign $\epsilon\in\{1,-1\}$ and $n\ge2$.
We shall construct a derivation which is nonzero on $S_n(\epsilon i/p)$
and zero on all the other members of the first family. We use two
rational linear forms on logarithms, one to distinguish the two signs
at $p$ and the other to distinguish $p$ from the other primes.
Both will vanish on $\tau$, so the choices of logarithms do not matter.

Write $a=-\log(1-i/p)$. We claim that $a$ and $\bar a$ are linearly
independent modulo the rational span of $\tau$ and the $\log q$ for
odd primes $q$. First, the logarithms of all primes are independent
modulo $\Q\tau$, by clearing denominators, exponentiating and using
unique factorization. The linear form which is $1$ on $\log 2$
and $0$ on $\tau$ and the logarithms of the odd primes sends
\[
                 a+\bar a=2\log p-\log(p^2+1)
\]
to $-1$, since $p^2+1$ has $2$-adic valuation one.
On the other hand, $a-\bar a$ cannot lie in $\Q\tau$.
Otherwise $\rho=(p+i)/(p-i)$ would be a root of unity and
\[
                   \rho+\rho^{-1}=\frac{2(p^2-1)}{p^2+1}
\]
would be a rational algebraic integer strictly between $1$ and $2$.
Choose a rational linear form vanishing on $\tau$ and nonzero on
$a-\bar a$. Precomposing it with $v\mapsto v-\bar v$ gives a form
which vanishes on $\tau$ and on all real numbers, and is nonzero on
$a-\bar a$. Applied to a putative relation, this shows that $a$ and
$\bar a$ have equal coefficients. The calculation with $\log 2$ then
shows that both coefficients are zero.

We may therefore choose a $\Q$-linear form $f:\C\to\Q$ vanishing
on $\tau$ and the logarithms of all odd primes, with
$f(\Li_1(\epsilon i/p))=2$ and $f(\Li_1(-\epsilon i/p))=0$.
Choose a second $\Q$-linear form $y:\C\to\Q$ with $y(\tau)=0$ and
$y(\log q)=\delta_{pq}$ for each odd prime $q$.

For any path to $z=\pm i/q$ the logarithm $B$ of \eqref{matrix}
satisfies
\[
                f(B)=0,\qquad y(B)=-\delta_{pq},
\]
because $\exp(B+\log q)$ is a fourth root of unity. By
\eqref{first}, on a block of length $N\ge1$ the two de Rham velocities are
\[
   X=-2f(\Li_1(U))e_{10},\qquad
   Y=-2y(\Li_1(U))e_{10}-2y(B)\sum_{j=1}^{N-1}e_{j+1,j},
\]
where $e_{ij}$ is a matrix unit. If $1\le r<N$, then
$[Y,e_{r0}]=-2y(B)e_{r+1,0}$, and the bracket is zero for $r=N$.
Starting at $X$ and bracketing on the left $n-1$ times by $Y$ gives
\begin{equation}\label{spike}
    (\operatorname{ad}Y)^{n-1}X
          =(-2y(B))^{n-1}(-2f(\Li_1(U)))e_{n0},
\end{equation}
where we put $e_{n0}=0$ for $N<n$. This is the bracket
of \cite[\S5]{H3} in column coordinates.

We take these brackets in the Betti Lie algebra of each finite
direct sum. Conjugation by $P$ takes the bracket to the one
computed in \eqref{spike}. By Section~\ref{sec:derivations} a
single derivation realizes these velocities. Projecting to shift
$-2n$ leaves \eqref{spike} unchanged. The resulting derivation $E$
kills $K_{\le2}$, hence $\cP$ and $\Lambda$. At a root of unity
other than $1$ we have $B\in\Q\tau$ on every path. Both $f(B)$ and $y(B)$ vanish,
so \eqref{spike} is zero since $n-1>0$. Thus $E$ kills $K_6$,
including all continuations in its definition.

For $q\ne p$ the factor involving $y$ vanishes. At $q=p$ the initial
entry selects the desired sign. Reading the first column of
$E(P)=A_P(E)P$ on the radial branches gives, for $\delta=\pm1$,
\[
 E(S_m(\delta i/q))=
 \begin{cases}
 -4\cdot 2^{n-1}&(m,q,\delta)=(n,p,\epsilon),\\
 0&\text{otherwise}.
 \end{cases}
\]
This proves the first assertion by the criterion of
Section~\ref{sec:period}.

For the second assertion take $\epsilon=1$ and choose conjugate
paths as in Section~\ref{sec:single}. The reflected paths end at
$-i/q$, so $E$ kills their matrix entries and also those of the
signed conjugate matrices. It follows from \eqref{diff} that the
derivative of $R(P)$ through grade $n$ is just \eqref{spike}.
Hence $2\eta_n E(D_n(i/p))=-4\cdot2^{n-1}$, and $E$ fixes all the
other $D_m(i/q)$ with $m\le n$. The same criterion proves the result.
\end{proof}

\section{Affine logarithms and the quadratic case}\label{sec:affine}

Let $\Q\subseteq F\subseteq\cF$. Put $d_F=[F(\tau):F]$ and
$V_F=\operatorname{span}_F(\{1\}\cup\Lambda)$. The distinction
between $\Q$-linear and $F$-linear independence of the pairs is
important in the following extension of \cite{H4}.
For $F=k$, assertion (iii) below is the strong four exponentials
conjecture of \cite[\S1.1]{W}, proved in \cite[Corollary 1.3]{S}.
The last two assertions for $F=k$ are the sharp three and five
exponentials conjectures as stated by Waldschmidt
\cite[slide 31]{W3}, \cite[Conjecture 1.5]{W}.

\begin{cor}\label{extra}
The following are equivalent.
\begin{enumerate}
\item $d_F\ne2$.
\item If $u,v,uv\in V_F$, then $u\in F$ or $v\in F$.
\item For every two pairs $x_1,x_2$ and $y_1,y_2$ each linearly
independent over $F$, at least one $x_i y_j$ lies outside $V_F$.
\end{enumerate}
Each of the next two assertions, taken separately, is equivalent
to $d_F>2$. Here $\alpha$, $\gamma$ and all the shifts $\beta_i$,
$\beta_{ij}$ range over $F$.
\begin{itemize}
\item For $x_1,x_2,y\in\C^\times$, if the exponentials of
$x_1y-\beta_1$, $x_2y-\beta_2$ and $\gamma x_1/x_2-\alpha$
are algebraic, then $x_2y=\beta_2$ or $\gamma x_1=\alpha x_2$.
\item Under the hypotheses defining $\cE(F)$, if also
$\exp(\gamma x_2/x_1-\alpha)$ is algebraic, then all four products
equal their shifts and $\gamma x_2=\alpha x_1$.
\end{itemize}
\end{cor}

\begin{proof}
Write $W=F+F\tau$. If $u,v,uv\in V_F$, write each of them as
an element of $W$ plus a finite $F$-linear combination of members
of $\cL$. For any $F$-linear form $f:\C\to F$ vanishing on $W$,
replace each $w\in\cL$ by $w+t f(w)$. The algebraic independence
of $\cL$ over $F(\tau)$ gives, as in Section~\ref{sec:sharp},
\[
           (u+t f(u))(v+t f(v))=uv+t f(uv).
\]
If $u\notin W$, take $f(u)\ne0$. Comparison of the coefficients
of $t^2$ and $t$ gives $f(v)=0$ and $v=f(uv)/f(u)\in F$.
The same argument applies with $u$ and $v$ interchanged.
If $u,v\in W$, then $f(uv)=0$ for every such $f$, so $uv\in W$.
If both $u$ and $v$ lie outside $F$, their product has a nonzero
coefficient of $\tau^2$ on expansion. Since $\tau\notin F$ and
$uv\in W$, this forces $d_F=2$.

Now suppose the two pairs are independent over $F$ and all
four products belong to $V_F$. The same substitution in the
determinant, followed by the observation at the beginning of
the proof of Theorem~\ref{sharp} with $E=F$, gives $f(x_i y_j)=0$
for all $i,j$. Thus all four products are in $W$. If $\tau\in F$,
this contradicts $x_2/x_1\notin F$. If $d_F>2$, write the matrix
of products as $B+\tau A$ with $A,B$ over $F$. The polynomial
$\det(B+TA)$ vanishes identically, so the same observation gives
$A=0$, again a contradiction. When $d_F=2$, $W=F(\tau)$ is a field.
Taking $u=v=\tau$ in (ii) and $x=y=(1,\tau)\tr$ in (iii) gives
the two counterexamples.

For $d_F>2$, we have $\Lambda\cap F=\{0\}$. Indeed the independence
of $\cL$ over $F(\tau)$ reduces this intersection to $\Q\tau\cap F$.
In the three-exponential assertion, $x_2y$ and $\gamma x_1/x_2$
belong to $V_F$, and so does their product $\gamma x_1y$.
By (ii) one factor belongs to $F$. Its difference from its shift
belongs to $\Lambda\cap F$, so that difference is zero.
For five exponentials the necessity part of the proof of
Theorem~\ref{sharp} gives $xy\tr=\beta$, whence $x_2/x_1\in F$.
The fifth difference is again in $\Lambda\cap F$.

For $d_F=2$ use $\tau^2+b\tau+c=0$ as in \eqref{quad}.
For the three-exponential test set
\[
  x_1=\tau,\quad x_2=1,\quad y=\tau+b,\quad
  (\beta_1,\beta_2,\gamma,\alpha)=(-c,b,1,0).
\]
The three differences are $0,\tau,\tau$ and both alternatives fail.
For five exponentials take $x,y$ and $\beta$ as in \eqref{quad},
so $M=\tau I_2$. With $\gamma=1$ and $\alpha=b$, the fifth
difference is also $\tau$. For $d_F=1$ the same examples work
with $b=0$ and $c=-\tau^2$.
\end{proof}

\section{Adjoining multiple zeta values}\label{sec:mzv}

We use the convention
\[
  \zeta(s_1,\ldots,s_r)=
    \sum_{1\le m_1<\cdots<m_r}\frac{1}{m_1^{s_1}\cdots m_r^{s_r}},
       \qquad s_j\ge1,\quad s_r\ge2.
\]
Let $\cZ$ consist of these convergent values together with the empty
value $1$. We cannot simply replace $\cP$ by $\cP(\cZ)$ in
Theorem~\ref{period}. For example, $D_3(-1)=-3\zeta(3)/4$ is
nonzero, belongs to $\Q(\cZ)$ and is a rational linear combination
of the members of $\cB_3$. For Theorem~\ref{sharp}, however, it
suffices to retain the independence of the logarithms.

\begin{thm}\label{extension}
The family $\cL$ is algebraically independent over
$K_8=\cP(\cD,\cZ)^{\alp}$. Consequently \eqref{cases} holds for
every $\Q\subsetneq F\subseteq K_8$. For $F_{\R}=\Q(\cD,\cZ)$ we have
\[
                  \cE(F_{\R})=\{0\}\cup\tau\GL_2(\Q).
\]
\end{thm}

\begin{proof}
Start with the derivation $D=E_f$ of \eqref{first}, prescribing its
values arbitrarily on $\cL$. We first show that $D$ already kills
the multiple zeta values. We will then change $D$, one grade at a
time, so that it also kills $\cD$, without changing its values on
$\cP$, $\cL$ or $\cZ$.

For a geometric triangular matrix $Q$ write $k(Q)$ for the field of
its entries over $k$. Consider all such $Q$ satisfying
\begin{equation}\label{aux}
   [H(\tau)^{-1}Q]_1\text{ has rational entries},\qquad
                   k(Q^\ast)\subseteq k(Q).
\end{equation}
Equation \eqref{first} shows that $D$ kills every $k(Q)$ in
\eqref{aux}, since $f(\tau)=0$. Any derivation killing $k(Q)$
also kills $R(Q)$, by the second condition.

We check \eqref{aux} for the truncated path systems from $(0,1)$ to
$(1,-1)$. In the basis of normalized loop generators of
Section~\ref{sec:path} the adjacent entries vanish. Indeed the
regularized straight path series $\Phi$ has no degree-one term.
It follows that $\Phi^{-1}X_1\Phi$ has no degree-two term.
Consequently the column belonging to a word of length $j$ has no
contribution in length $j+1$. The rational change of Betti basis
to the geometric path matrix changes its normalized adjacent entries
by rational numbers.

In this basis each column of length $j$ is $\tau^j$ times a real
column. Indeed, the coefficients of the associator $\Phi$ are
real, and taking products and inverses preserves this property.
In \cite{Lean} the reality of the coefficients follows from their
expression as real linear combinations of Hoffman values of the
same weight, i.e.\ multiple zeta values with indices in $\{2,3\}$.
For the spanning result see Brown \cite[Corollary 1.6]{Brown}
and for the numerical basis see OpenAI \cite[Theorem 1.2]{E}.
Complex conjugation therefore multiplies a column of length $j$
by $(-1)^j$. A rational change of Betti basis preserves the field
of entries. This proves the second condition in \eqref{aux}.

At each truncation the straight path vector is in the rational
Betti span of the columns, so its word coefficients belong to
$k(Q)$. By Kontsevich's iterated integral formula
\cite[\S9, p.~510]{ZK}, the coefficients of the admissible words
give, up to sign, the multiple zeta values. We use the realization
of this formula in \cite{Lean}. For the geometric construction see
Goncharov and Manin \cite{GM} and \cite[\S3]{E}. Thus a derivation
fixing all the fields in \eqref{aux} fixes $\cZ$.

\begin{samepage}
We next show how to make a correction without changing the derivative
of any entry of these matrices. Suppose $D$ fixes all the fields in
\eqref{aux}. We claim that there is a derivation $T$ with
\[
                  A_P(T)=D(R(P))
\]
on all geometric triangular systems simultaneously. To see this,
write $R(P)=P B_P(D_0)P^{-1}$ as in Section~\ref{sec:single}.
By the product rule,
\begin{equation}\label{tangent}
 D(R(P))=P\bigl(D(B_P(D_0))+[B_P(D),B_P(D_0)]\bigr)P^{-1}.
\end{equation}
Since $D$ is rational linear, the first term in parentheses is a
Betti velocity by (ii) of Section~\ref{sec:derivations}. The commutator
is also a Betti velocity, by taking the Lie bracket on each direct
sum. Adding the corresponding derivations gives $T$.
\end{samepage}

Project $T$ to shift $-2n$ with $n\ge2$, obtaining $E_n$. It kills
$K_{\le2}$ and has $A_P(E_n)=[D(R(P))]_n$. On any auxiliary $Q$
this velocity is zero by \eqref{aux}, so $E_n$ also kills $k(Q)$.
On each geometric pair $P,P^\ast$ the two velocities are opposite,
since $R(P^\ast)=-R(P)$. As in \eqref{diff}--\eqref{twice},
\[
 [E_n(R(P))]_j=0\quad(j<n),\qquad
 [E_n(R(P))]_n=2[D(R(P))]_n .
\]
Thus $D-\tfrac12 E_n$ kills $[R(P)]_n$ and agrees with $D$ in
all smaller grades. It also agrees with $D$ on $K_{\le2}$ and
on every $k(Q)$ in \eqref{aux}.

Starting with $E_f$, make the corrections from $2$ through $N$
and denote the resulting derivation by $\partial_N$. By
\eqref{top} we have $\partial_N(D_n(z))=0$ for every $N\ge n$. For an arbitrary complex number we need not have
eventual constancy. To obtain a derivation on all of $\C$, extend
the map taking an eventually constant sequence to its eventual
value to a $\C$-linear functional $h$ on the space of all complex
sequences. Then
\[
                 x\longmapsto h\bigl((\partial_N x)_N\bigr)
\]
is a derivation by the product rule for each $\partial_N$ and the
$\C$-linearity of $h$. It takes the prescribed values on $\cL$
and vanishes on $\cP$, $\cZ$ and $\cD$. By separability it kills
$K_8$. This proves algebraic independence, and the argument of
Section~\ref{sec:sharp} gives \eqref{cases}.

Finally, $F_{\R}$ is a real subfield of $K_8$. By Euler's
formula for $\zeta(2)$ we have $\tau^2=-4\pi^2=-24\zeta(2)\in F_{\R}$.
In particular $F_{\R}$ strictly contains $\Q$, since $\tau$ is
transcendental. As $\tau\notin F_{\R}$, we have $d_{F_{\R}}=2$.
\end{proof}

The independence of $\cL$ and the classification \eqref{cases}
still hold if we adjoin to $K_8$ the entries of all geometric
triangular systems satisfying \eqref{aux} and then take the
algebraic closure in $\C$. The first condition is needed. For example, the Kummer matrix with lower entry $\log 2$
satisfies the second condition and would put $\log 2$ in the
coefficient field. We can choose $\log 2$ as a member of $\cL$.

\section{Three, four and five exponentials}\label{sec:tests}

We first extend Corollary~\ref{extra} to the field $K_8$ of
Theorem~\ref{extension}. We keep the notation $k=\K$ and
$V_F=\operatorname{span}_F(\{1\}\cup\Lambda)$.

\begin{thm}\label{alltests}
For every subfield $F$ of $K_8$, the product assertion and the strong
four exponentials assertion of Corollary~\ref{extra} each hold if and
only if $d_F\ne2$. The sharp three and five exponentials assertions
each hold if and only if $d_F>2$.
\end{thm}

\begin{proof}
The proof of Corollary~\ref{extra} uses the algebraic independence
of $\cL$ over $F(\tau)$ and the classification of differences.
Both follow from Theorem~\ref{extension}, with the exceptional case
$F=\Q$ as in Section~\ref{sec:sharp}. The examples in degrees one
and two use only $F$ and $\tau$.
\end{proof}

For the familiar forms of the tests, take $F=k$. Then $d_F$ is
infinite. In particular two pairs independent over $k$ cannot have
all four products in $V_k$. This is the strong four exponentials
theorem of OpenAI \cite[Corollary~1.3]{S}. In the sharp test the
pairs need only be independent over $\Q$. The shifts then enter
the hypotheses separately.

\begin{cor}\label{threefive}
Let $x_1,x_2,y\in\C^\times$ and $\alpha,\beta_1,\beta_2,\gamma\in k$.
\begin{enumerate}
\item If $\gamma\ne0$, at least one of
$\exp(x_1y),\exp(x_2y),\exp(\gamma x_1/x_2)$ is transcendental.
\item If
\[
  \exp(x_1y-\beta_1),\qquad \exp(x_2y-\beta_2),\qquad
  \exp(\gamma x_1/x_2-\alpha)
\]
are algebraic, then $x_2y=\beta_2$ or $\gamma x_1=\alpha x_2$.
\item If $x_2y$ and $x_1/x_2$ are transcendental, at least one of
$x_1y,x_2y,x_1/x_2$ lies outside $V_k$.
\item Let $x_1,x_2$ and $y_1,y_2$ be two pairs, each independent over
$\Q$. Let $\beta_{ij}\in k$. If the four numbers
$\exp(x_i y_j-\beta_{ij})$ and the number
$\exp(\gamma x_2/x_1-\alpha)$ are algebraic, then
$x_i y_j=\beta_{ij}$ for every $i,j$ and $\gamma x_2=\alpha x_1$.
\end{enumerate}
\end{cor}

\begin{proof}
Parts (ii) and (iv) follow from Theorem~\ref{alltests}. Setting the
three additive shifts in (ii) equal to zero gives (i). For (iii)
apply the product assertion to $x_2y$ and $x_1/x_2$. Their product
is $x_1y$, whose transcendence need not be assumed.
\end{proof}

For $u,v,w\in\Lambda$ and $\gamma\in k$, the equality
$uv=\gamma w$ implies $uv=0$. Indeed $u$ or $v$ belongs to
$k\cap\Lambda=\{0\}$. In particular $\exp(\pi^2)$ is transcendental,
by taking $u=i\pi$, $v=-i\pi$ and $\gamma=1$.
More generally, for nonzero $u,v\in\Lambda$, the product $uv$ does
not belong to $V_k$. Thus $\exp((uv-\alpha)/\gamma)$ is transcendental
for every $\alpha\in k$ and $\gamma\in k^\times$.

\section{Products of logarithms}\label{sec:products}

In the following criterion the two logarithms can be equal, and one
can take any branches. We have $K_8\cap\Lambda=\Q\tau$, since
$\cL$ is algebraically independent over $K_8$.

\begin{cor}\label{logs}
For $u,v\in\Lambda$ we have
\[
 uv\in V_{K_8}\quad\Longleftrightarrow\quad
 u\in\Q\tau\ \text{or}\ v\in\Q\tau.
\]
If $u,v\ne0$, then
\[
 uv\in K_8\quad\Longleftrightarrow\quad
 u\in\Q\tau\ \text{and}\ v\in\Q\tau.
\]
If $uv\ne0$ and at least one of $\exp(u),\exp(v)$ is not a root
of unity, then $\pi^2$ and $uv$ are algebraically independent over
$\cF_0$.
\end{cor}

\begin{proof}
Since $\tau\in K_8$, the product assertion of Theorem~\ref{alltests}
applies with $F=K_8$. This proves the first implication. The converse
follows by scalar multiplication. If the nonzero product belongs to
$K_8$, division by the factor in $K_8$ puts the other factor there
as well. The reverse implication is immediate.

A logarithm belongs to $\Q\tau$ precisely when its exponential is
a root of unity. Hence in the last assertion $uv$ is transcendental
over the algebraically closed field $K_8$. This field contains
$\cF_0$ and $\pi^2=-\tau^2/4$. By Theorem~\ref{period}, $\tau$ is
transcendental over $\cF_0$, so the same holds for $\pi^2$.
\end{proof}

For positive algebraic $a,b$ different from one this gives
\[
 \pi^2,\quad \log(a)\log(b)
 \qquad\text{algebraically independent over }\cF_0 .
\]
They are even linearly independent over $K_8$, since the first
belongs to that field and the second does not. In particular they are linearly
independent over $\Q$, which gives the weak four exponentials
assertion. The distinction between the two equivalences
in Corollary~\ref{logs} already occurs for $u=\tau$ and $v=\log 2$.

\subsection{Adjoining two numbers to the Dirichlet values}
Keep $a,b$ positive and algebraic, both different from one.
Let $\chi$ run through the primitive Dirichlet characters, including
the character of conductor one, and take $n\ge2$ with
$\chi(-1)=(-1)^{n-1}$. The family $L(n,\chi)$ indexed by these
pairs is algebraically independent over $k$ by OpenAI
\cite{E,Lean}. Each value belongs to $\cF_0$ by
Section~\ref{sec:series}. Hence we may adjoin both $\pi^2$ and
$\log(a)\log(b)$ to the family and retain algebraic independence
over $k$. Indeed a polynomial relation, viewed as a polynomial
in the last two variables, would have all its coefficients zero
by Corollary~\ref{logs}. Independence of the Dirichlet values
then forces the original polynomial to vanish.

In particular, taking the odd character of conductor four in
weight two and the trivial character in weight three gives
\[
  \sum_{m\ge0}\frac{(-1)^m}{(2m+1)^2},\qquad \zeta(3),\qquad
  \pi^2,\qquad \log(a)\log(b).
\]
These four numbers are algebraically independent even when $a=b$.

We can include a volume as well. If $G$ is Catalan's constant
and $V$ is the volume of the figure-eight knot complement in
curvature $-1$, then
\[
           G,\quad \zeta(3),\quad V,\quad \pi,\quad \log(a)\log(b)
\]
are algebraically independent over $k$. Indeed the two regular ideal
tetrahedra in the decomposition of the complement give
$V=2D_2(\e^{\pi i/3})$ \cite[\S3.1]{K3}. Let $\chi_{-3}$ be the
nontrivial character modulo three. By \eqref{signed} and the identity
\[
 \sin(\pi m/3)=\frac{\sqrt3}{2}(-1)^{m+1}\chi_{-3}(m)
\]
we obtain
\[
 V=\sqrt3\sum_{m\ge1}\frac{(-1)^{m+1}\chi_{-3}(m)}{m^2}
   =\frac{3\sqrt3}{2}L(2,\chi_{-3}),
\]
since $\chi_{-3}(2)=-1$. This adds a distinct Dirichlet value
multiplied by a nonzero algebraic number. Replacing $\pi^2$ by
$\pi$ preserves the transcendence degree. The Whitehead link
complement has volume $4G$ by its regular ideal octahedron
decomposition \cite[\S3.1]{K3}, so the ratio of these two volumes
is transcendental.

\subsection{Common real exponents}
Let $a,b$ be positive, multiplicatively independent algebraic numbers.
For real $s$,
\[
           a^s,b^s\in k \quad\Longleftrightarrow\quad s\in\Q.
\]
Indeed $\log a,\log b$ are linearly independent over $\Q$.
If both powers were algebraic and $s$ were irrational, this
pair and $1,s$ would contradict ordinary four exponentials. The converse follows by clearing denominators.

For distinct primes $p,q$, it suffices that $p^s$ be rational and
$q^s$ algebraic to conclude that $s$ is an integer. Write $s=m/n$
with $m,n$ coprime and $n>0$. Taking the $p$-adic valuation of
$(p^s)^n=p^m$ gives $n\mid m$. Thus $n=1$. In particular both
powers are rational precisely for integral $s$.

\subsection{Larger arrays}
Suppose every two entries of a list $x_1,\ldots,x_m$ are independent
over $\Q$, and likewise for $y_1,\ldots,y_n$, where $m,n\ge2$.
The conclusion for algebraic shifts follows on every two by two
subarray. With zero shifts, let $A_i$ be the set of indices $j$
for which $\exp(x_i y_j)$ is algebraic. Then
\[
             \sum_{i=1}^{m}\binom{|A_i|}{2}\le\binom n2 .
\]
Indeed a pair of columns counted in two rows would give four
algebraic exponentials. With independence over $k$ the same bound
holds for $A_i=\{j:x_i y_j\in V_k\}$ by strong four exponentials.

In either case, if $N=\sum_i |A_i|$, Cauchy--Schwarz gives
\[
   N^2\le m\sum_i |A_i|^2
       =mN+2m\sum_i\binom{|A_i|}{2}\le mN+mn(n-1).
\]

\section{A choice of coefficient field}\label{sec:choice}

Let $\Omega$ be any algebraically closed subfield of $\C$ containing
$\Lambda$. Enumerate a rational basis of $\Lambda$ as
$z_0=\tau,z_1,z_2,\ldots$. There are countably many algebraic numbers and each
nonzero one has countably many logarithms. The logarithms of the
primes are rationally independent, so the dimension is infinite.

\begin{prop}\label{choose}
There is an algebraically closed subfield $B$ of $\Omega$ over which
the $z_i$ are algebraically independent and
$\Omega=B(\Lambda)^{\alp}$. For $\Omega=K_8(\Lambda)^{\alp}$ the
choice can be made so that
\[
                \cF_0\subseteq B,\qquad B(\tau)^{\alp}=K_8 .
\]
\end{prop}

\begin{proof}
By \cite[Corollary~1.3]{S} the $z_i$ are algebraically independent
over $k$. Choose a transcendence basis $U$ of $\Omega$ over
$k(\Lambda)$ and put $B=k(U)^{\alp}$. The union of $U$ and the
family of logarithms is algebraically independent over $k$, which
gives both assertions in the general case.

For the specified field choose $U$ instead as a transcendence basis
of $K_8$ over $\cF_0(\tau)$ and put $B=\cF_0(U)^{\alp}$. Since $\tau$
is transcendental over $\cF_0$, it remains transcendental over $B$.
The logarithms $z_i$ for $i>0$ are algebraically independent over
$K_8$ by Theorem~\ref{extension}. This proves the assertion.
\end{proof}

\section{Maximal subfields and the two tests}\label{sec:fields}

Fix $B$ and the basis of Proposition~\ref{choose}. Choose distinct
positive integers $e_0,e_1,\ldots$ with $e_0=1$. Put
\[
  t=\tau,\quad S=\{e_i:i\ge0\},\quad
  c_i=z_i/t^{e_i},\quad F_e=B(c_1,c_2,\ldots)^{\alp}.
\]
Thus $c_0=1$. We keep $e$ in the notation for the field, since the
assignment of exponents to logarithms matters.
A set $S$ is sum-free if $(S+S)\cap S$ is empty. A Sidon set is one
in which the sum determines the unordered pair, with repetitions
allowed.

\begin{thm}\label{sidon}
The field $F_e$ is maximal among proper algebraically closed subfields
of $\Omega$, and $\Omega=F_e(t)^{\alp}$.
\begin{enumerate}
\item The assertion $\cE(F_e)=\{0\}$ holds precisely when $S$ is
sum-free. The same criterion applies separately to the product
assertion and the sharp three and five exponentials assertions.
\item The strong four exponentials assertion holds precisely when
$\{0\}\cup S$ is a Sidon set.
\item For every integer $h\ge1$ the sequence can be chosen so that
no nonzero polynomial over $F_e$ of total degree at most $h$ vanishes
on a finite subfamily of the $z_i$. Every proper extension of $F_e$
inside $\Omega$ admits a nontrivial linear relation among terms of
the full sequence $(z_i)_{i\ge0}$.
\end{enumerate}
\end{thm}

\begin{proof}
The change of variables $z_i=c_it^{e_i}$ for $i>0$ is invertible
over $B(t)$. Thus $t,c_1,c_2,\ldots$ are algebraically independent
over $B$. In particular $t$ is transcendental over $F_e$ and
$\Omega=F_e(t)^{\alp}$. For any $w\in\Omega\setminus F_e$ we have
$\operatorname{trdeg}_{F_e} F_e(w,t)=1$, so $t$ is algebraic over
$F_e(w)$. This proves maximality. Writing $F=F_e$, we have
\[
      F\cap\Lambda=\{0\},\qquad
      V_F=\bigoplus_{a\in\{0\}\cup S} F t^a .
\]

\emph{The sharp tests.}
Suppose $S$ is sum-free. Write
$xy\tr=\beta+\sum_i A_ic_it^{e_i}$, with $\beta$ over $F$ and
finitely many nonzero rational matrices $A_i$. The determinant
vanishes identically in $t$. Its constant, linear and quadratic parts
in the $A_i$ are supported on the disjoint sets $\{0\}, S, S+S$, respectively.
The linear coefficients vanish separately. In a quadratic coefficient
the different unordered pairs $\{i,j\}$ with the same sum give
distinct monomials $c_i c_j$ in the independent $c_l$ for $l>0$.
This also holds for pairs containing zero. Their coefficients are
rational, since this part uses only the $A_i$. Hence
\[
                 \det\Bigl(\beta+\sum_i A_i T_i\Bigr)=0
\]
identically in independent indeterminates. Varying one $T_i$ at
a time at the original point gives $A_i=0$ by the determinant
observation of Section~\ref{sec:sharp} over $\Q$. The zero matrix
occurs by taking both pairs equal to $(1,\sqrt2)$
and the shifts equal to the products.

If $u,v,uv\in V_F$, the product of the two nonconstant parts is
supported on $S+S$ and must vanish. This proves the product assertion.
In the sharp three exponentials test the factors $x_2y,\gamma x_1/x_2$
have product $\gamma x_1y$. The factor in $F$ equals its shift since
$F\cap\Lambda=\{0\}$. In the five exponentials test the first four
equalities put $x_2/x_1$ in $F$, and the fifth equality follows for
the same reason.

Conversely, if $e_i+e_j=e_l$, put $c=z_i z_j/z_l=c_i c_j/c_l\in F^\times$.
The product assertion fails for $z_i,z_j$, and
\[
       \binom{c}{z_i}\begin{pmatrix}1&z_j/c\end{pmatrix}
       =\begin{pmatrix}c&z_j\\ z_i&z_l\end{pmatrix}.
\]
Both pairs are independent over $F$. Use the shift $c$ at the upper
left and zero elsewhere. For the fifth exponential take $\gamma=c$,
$\alpha=0$. This disproves both sharp assertions. For the sharp
three exponentials test take $x_2=1$, $x_1=z_j/c$, $y=z_i$,
$\gamma=c$ and all additive shifts zero.

\emph{The strong test.}
If $\{0\}\cup S$ is Sidon, substitution $T_a=t^a$ is injective on
homogeneous quadratics over $F$ in these variables, including $T_0$.
Write the four products as linear forms in the variables. Their
determinant is a quadratic vanishing after substitution and therefore
vanishes identically. Varying each variable and applying the same
determinant observation over $F$ forces all coefficient matrices to
vanish. This contradicts independence of the pairs.

Conversely, a collision $a+b=c+d$ of different unordered pairs gives
\[
   \binom{t^a}{t^c}\begin{pmatrix}1&t^{d-a}\end{pmatrix}
   =\begin{pmatrix}t^a&t^d\\ t^c&t^b\end{pmatrix}.
\]
Since $a\ne c$ and $a\ne d$, the pairs are independent over $F$.

\emph{Bounded degrees.}
Take $e_i=(h+1)^i$. Distinct monomials of total degree at most $h$
give different powers of $t$ by uniqueness of base-$(h+1)$ expansion.
For any proper extension $F'$ of $F$ in $\Omega$, the field $F'(t)$
has finite dimension over $F'$ and contains the infinite family
$(z_i)$. Thus even linear independence fails.
\end{proof}

The positive odd integers are sum-free, while $1+5=3+3$. They give
the sharp tests without the strong one. The powers of three give
both, by uniqueness of ternary expansion. Taking all positive
integers gives neither, since $1+1=2$.

\subsection{Which sequences give the same field?}
\begin{prop}\label{rigid}
Put $K=B(t)^{\alp}$. For every sequence as above,
$F_e\cap K=B$. If $e\ne f$, then
\[
                    F_e\ne F_f,\qquad (F_eF_f)^{\alp}=\Omega .
\]
More precisely, put $d_i=e_i-f_i$, choose $j$ with $d_j\ne0$ and let
\[
       H=B\bigl(c_i^{d_j}/c_j^{d_i}:i>0,\ i\ne j\bigr)^{\alp}.
\]
Then $F_e\cap F_f=H$, and $H$ is a maximal proper algebraically
closed subfield of each.
\end{prop}

\begin{proof}
The $c_i$ for $i>0$ are algebraically independent over $K$.
An element of $K$ transcendental over $B$ stays transcendental
after they are adjoined, which proves the first assertion.

The generators for $F_f$ are $c'_i=c_i t^{d_i}$. Their indicated
quotients agree with those for $F_e$. Thus $H$ is contained in both
fields. Adjoining $c_j$ to $H$ recovers a nonzero integral power of
every $c_i$, and similarly for $c'_j$. Consequently
\[
            F_e=H(c_j)^{\alp},\qquad F_f=H(c'_j)^{\alp}.
\]
The displayed generators of $H$ together with $c_j$ are algebraically
independent over $B$. Indeed on any finite set the monomial substitution
is invertible up to taking $|d_j|$-th roots, so it preserves the
transcendence degree. Now $c'_j=c_jt^{d_j}$ is transcendental over
$F_e$. Applying the first argument with base $H$ gives
$F_e\cap F_f=H$. Each extension has transcendence degree one,
which proves maximality. Finally $c'_j/c_j=t^{d_j}$, giving the
assertion about the compositum.
\end{proof}

For fixed $B$, basis and $S$ we obtain a family of cardinality
continuum. Partition
the indices greater than zero into pairs and interchange the two
exponents in an arbitrary collection of the pairs. Proposition~\ref{rigid}
distinguishes the resulting fields. Taking $\Omega=\C$ and $S$
the odd positive integers gives such a family of maximal proper
algebraically closed subfields on which all the sharp tests hold
and the strong test fails.

\subsection{The rank of an intersection}
Fix $e$ and let $f$ run through a finite collection $\mathcal A$
of sequences. Put
\[
  H_{\mathcal A}=F_e\cap\bigcap_{f\in\mathcal A} F_f,\qquad
  W_{\mathcal A}=\operatorname{span}_{\Q}
     \{(e_i-f_i)_{i>0}:f\in\mathcal A\}.
\]

\begin{thm}\label{intersectionrank}
For any further sequence $g$,
\[
 \operatorname{trdeg}_{H_{\mathcal A}} F_e=\dim_\Q W_{\mathcal A},
 \qquad H_{\mathcal A}\subseteq F_g\ \Longleftrightarrow\
         (e_i-g_i)_{i>0}\in W_{\mathcal A}.
\]
Thus, with $e$ fixed, two finite collections give the same
intersection if and only if their row spaces agree.
\end{thm}

\begin{proof}
Start with the generators $x_i=c_i$ for $i>0$ and the rows
$(e_i-f_i)_{i>0}$. Discard zero rows. For a nonzero row $d$,
choose $j$ with $d_j\ne0$. Replace the generators and each
remaining row $a$ by
\[
          x_i\longmapsto x_i^{d_j}/x_j^{d_i},\qquad
          a_i\longmapsto d_j a_i-d_i a_j,
\]
and discard $d$. Continue until no rows remain.

At every step write $L=B(x_i:i>0)^{\alp}$. For a row $d$
belonging to $F_f$ the elements $x_it^{d_i}$ lie in $F_f$.
This holds initially and is preserved by the two substitutions.
A zero row therefore means $L\subseteq F_f$.

For $d_j\ne0$ write $H$ for the algebraic closure in $\C$ of
the field generated over $B$ by the new quotients. We have
$H\subseteq L\cap F_f$ and $L=H(x_j)^{\alp}$, since the quotients
and $x_j$ determine the $d_j$-th powers of all the $x_i$.
Now $x_jt^{d_j}\in F_f^\times$ and $t$ is transcendental over $F_f$,
so $x_j$ is transcendental over $F_f$. An element of $L\cap F_f$
transcendental over $H$ would make $x_j$ algebraic over $F_f$,
since $L$ has transcendence degree one over $H$. Thus
$L\cap F_f=H$.

Each nonzero step lowers the dimension of the span of the rows by
one, since the linear map on rows has kernel $\Q d$. The corresponding
field extension has transcendence degree one. The first formula
follows by additivity in towers. Carry the extra row $e-g$ through
these same operations. It becomes zero precisely when it belongs
initially to $W_{\mathcal A}$. If it remains nonzero, a further
step gives a proper subfield. This proves the equivalence.
Applying it to every member of a second collection shows that
inclusion of intersections reverses inclusion of row spaces.
\end{proof}

For example, if $e\ne f$, a third field $F_g$ contains
$F_e\cap F_f$ precisely when $e-g$ is a rational multiple of
$e-f$. Otherwise its intersection with $F_e\cap F_f$ is a
maximal proper algebraically closed subfield of the latter.

The rank calculation also applies to an arbitrary collection
$\mathcal A$. With the same definitions one has
\[
  \operatorname{trdeg}_{H_{\mathcal A}}F_e
         =\min\{\dim_{\Q} W_{\mathcal A},\aleph_0\}.
\]
Indeed, choose a basis from the rows. If it is finite, the
intersection belonging to these basis rows is contained in every
$F_f$ by Theorem~\ref{intersectionrank}, so it already gives the
full intersection. Otherwise $n$ independent rows give the lower
bound $n$ for every positive integer $n$. The countably many
generators up to algebraic closure over $B$ give the upper bound.

\subsection{Generators for arbitrary intersections}
There is also a description which makes no choice of pivots.
For $m=(m_i)_{i>0}\in\bigoplus_{i>0}\mathbb Z$ put
$c^m=\prod_{i>0}c_i^{m_i}$. Then
\begin{equation}\label{orthogonals}
 H_{\mathcal A}
    = B\bigl(c^m:\ \textstyle\sum_i m_i w_i=0
                   \text{ for every } w\in W_{\mathcal A}\bigr)^{\alp}.
\end{equation}
Indeed, writing $d_i=e_i-f_i$, we have
$c^mt^{\sum_i m_i d_i}\in F_f^\times$. Since $t$ is transcendental
over $F_f$, the monomial belongs to $F_f$ precisely when this
sum is zero. This proves one inclusion.

Conversely, an element $u\in H_{\mathcal A}$ is algebraic over
$B(c_i:i\in I)$ for some finite $I$. Start the elimination in
Theorem~\ref{intersectionrank} with just these generators and the
restrictions of all the rows to $I$. At each step intersect the
current field with a field corresponding to a nonzero remaining
row. The proof of the theorem still applies and $u$ stays in
the intersection. The column used for that step vanishes in
every remaining row and stays zero. After at most $|I|$ steps
all rows are zero, even when $\mathcal A$ is infinite. The final
generators are Laurent monomials in the original $c_i$ and lie in
every $F_f$. Thus their exponents satisfy the equations in
\eqref{orthogonals}, and $u$ is algebraic over the field they
generate over $B$.

Write $M_{\mathcal A}$ for the group of finitely supported integer
solutions of these equations. By the membership test and
\eqref{orthogonals}, for any two collections $\mathcal A,\mathcal D'$
one has
\[
  H_{\mathcal A}\subseteq H_{\mathcal D'}
        \quad\Longleftrightarrow\quad
  M_{\mathcal A}\subseteq M_{\mathcal D'} .
\]
In particular the group determines the intersection uniquely
and is recovered from it.

For example, keep $e$ fixed and allow all permutations of finitely
many positive indices, keeping index zero fixed. The transpositions
force $m_i=m_j$ for every $i,j>0$. Finite support then gives $m=0$,
so the intersection is $B$. Even the odd exponents alone thus
yield a countable family of maximal fields satisfying the sharp
tests, failing the strong test and intersecting in $B$.

\subsection{Ratios with different exponents}
Put $K=B(t)^{\alp}$. For a fixed $e$, any family in $F_e$ has
the same transcendence degree over $B$ and over $K$. Indeed, if
the family is algebraically independent over $B$, it remains so
over $K$ since $t$ is transcendental over $F_e$. Apply this to a
transcendence basis chosen from the family. In particular
$\operatorname{trdeg}_B F_e=\aleph_0$.

\begin{prop}\label{mixed-ratios}
Let $y_j=z_{i_j}/t^{a_j}$, where $i_j>0$ and $a_j\ge0$ are integers.
Write $r$ for the number of distinct indices $i_j$. Put $\delta=1$
if two terms use the same index with different exponents, and
$\delta=0$ otherwise. Then
\[
  \operatorname{trdeg}_B B(y_j:j\in J)=r+\delta,\qquad
  \operatorname{trdeg}_K K(y_j:j\in J)=r .
\]
For a finite family this gives algebraic independence over $B$
precisely when $|J|=r+\delta$.
\end{prop}

\begin{proof}
Over $K$ the $y_j$ generate the same field as the indicated
$z_{i_j}$, which gives the second formula. If $\delta=0$,
each index contributes just one value, and these values are
independent even over $K$. If $\delta=1$, the quotient of two
terms gives a nonzero power of $t$. Thus $t$ is algebraic over
$B(y_j:j\in J)$. Adjoining $t$ recovers every $z_{i_j}$, and
$t$ and the distinct $z_{i_j}$ are independent over $B$.
\end{proof}

\section{Algebraic nomes}\label{sec:nomes}

For $q$ algebraic with $0<|q|<1$, take any logarithm $x$ of $q$
and put $z=x/\tau$. Then $\im z>0$. The class of $x$ in
$\Lambda/\Q\tau$ is independent of the branch. For $r$ such numbers
$q_1,\ldots,q_r$, let $\rho$ be their multiplicative rank, that is,
the rank of the group they generate modulo roots of unity.

\begin{prop}\label{nomes}
For arbitrary choices of the logarithms,
\[
     \operatorname{trdeg}_{K_8} K_8(z_1,\ldots,z_r)=\rho .
\]
Two arguments $z_1,z_2$ lie in the same $\GL_2^+(\Q)$-orbit if and
only if $q_1,q_2$ are multiplicatively dependent. In that case the
arguments are already related by $z_2=az_1+b$ with $a,b\in\Q$ and
$a>0$.
\end{prop}

\begin{proof}
For integers $m_i$,
\[
   \sum_i m_i x_i\in\Q\tau
   \quad\Longleftrightarrow\quad
   \prod_i q_i^{m_i}\ \text{is a root of unity}.
\]
Thus $\rho$ is the dimension of the span of the classes. Extend
a basis chosen from these classes to a basis of $\Lambda/\Q\tau$.
The corresponding $x_i$ are algebraically independent over $K_8$
by Theorem~\ref{extension}. Division by $\tau\in K_8^\times$
preserves independence. The remaining arguments are rational
linear combinations of $1$ and the chosen arguments.

Multiplicatively independent nomes therefore give algebraically
independent arguments, excluding any fractional linear relation.
In the dependent case the two classes are nonzero and proportional.
This gives the indicated affine relation, with $a>0$ since both
arguments lie in the upper half-plane. Its matrix has positive
determinant.
\end{proof}

Bertrand's question \cite[\S5]{Bertrand} concerns the values
$j(z_1),j(z_2)$. Each individual value is transcendental. This follows
for instance from Nesterenko's theorem \cite{Nest}. Here is another
way to see the individual assertion using the elliptic period
theorem in \cite{Lean}. If $j(z)$ were algebraic, then $z$ would
be a nonquadratic argument with algebraic invariant, by
Proposition~\ref{nomes}. The elliptic triple theorem gives
transcendence degree three for $z,j'(z),j''(z)$ over the mixed Tate
period field. But that field contains both $x$ and $\tau$, hence
also $z$. This is impossible. The argument does not give joint
algebraic independence of the two modular values.

\section{Polynomials in logarithms}\label{sec:polynomials}

Let $(x_i)_{i\in I}$ be any rationally independent family in
$\Lambda$. Here and below a polynomial involves only finitely
many variables. Put $L=k(x_i:i\in I)^{\alp}$.

\begin{prop}\label{polycrit}
We have
\[
     L\cap\Lambda=\operatorname{span}_{\Q}\{x_i:i\in I\}.
\]
In particular, for $P\in k[X_i:i\in I]$, the number $\exp(P(x))$
is algebraic precisely when $P$ is a rational linear combination
of the variables, with no constant term.
\end{prop}

\begin{proof}
A logarithm outside the indicated span could be added to the family
while preserving rational independence. By \cite[Corollary~1.3]{S}
the enlarged family would be algebraically independent over $k$,
so this logarithm could not lie in $L$. The reverse inclusion follows
since $\Lambda$ is a rational vector space. For the last assertion
use the injectivity of evaluation at $x$.
\end{proof}

Thus even for a rational function $R$ over $k$, the exponential
of $R(x)$ is transcendental unless $R$ reduces to a rational
linear form. Indeed evaluation at $x$ is injective
also on the rational function field.

\subsection{Monomial substitutions}
Write $A_j=(a_{ij})_{i\in I}$ for vectors of nonnegative integers
with finite support, indexed by $j\in J$. Then the family
\[
  \left(\prod_i x_i^{a_{ij}}\right)_{j\in J}
\]
is algebraically independent over $k$ if and only if the $A_j$
are linearly independent over $\Q$. In fact, a monomial of exponent
vector $d$ becomes one of exponent vector $\sum_j d_j A_j$.
Distinct vectors $d$ have distinct images precisely under the stated
condition, by clearing denominators and separating positive and
negative parts. If two images coincide the difference of the two
monomials gives a relation. Otherwise no polynomial can become zero
under substitution, and evaluation at $x$ is injective.

For instance the three products $x_1x_2,x_2x_3,x_3x_1$ are
algebraically independent, since the determinant of their exponent
matrix is two. Four products around a square satisfy
$(x_1x_2)(x_3x_4)=(x_2x_3)(x_4x_1)$. Both examples apply to
logarithms of distinct primes.

\section{Exponentials over the logarithm field}\label{sec:relative}

Put $T=k(\Lambda)^{\alp}$. For example, $\pi^2$ belongs to $T$,
although it does not belong to $\Lambda$. The following consequence
of OpenAI's Schanuel theorem \cite{S} gives more than transcendence
of its exponential.

\begin{thm}\label{relative}
For any family $(w_i)_{i\in I}$ in $T$,
\[
 \operatorname{trdeg}_{T} T(\e^{w_i}:i\in I)
 = \dim_{\Q}\operatorname{span}_{\Q}
           \{w_i+\Lambda:i\in I\}
     \quad\text{in }T/\Lambda .
\]
\end{thm}

\begin{proof}
Choose a subfamily whose classes form a basis of the span.
For every $j$ some nonzero integral multiple of $w_j$ is an
integral combination of the chosen elements modulo $\Lambda$.
Exponentiating shows that $\e^{w_j}$ is algebraic over the field
obtained by adjoining the chosen exponentials to $T$.

It remains to show that any finite list of the chosen exponentials
is algebraically independent over $T$. Write the corresponding
arguments as $w_1,\ldots,w_r$. A polynomial relation over $T$
would use only finitely many coefficients.
Choose rationally independent $x_1,\ldots,x_m\in\Lambda$ such that
these coefficients and $w_1,\ldots,w_r$ are algebraic over
$\Q(x_1,\ldots,x_m)$. This is possible by taking a rational basis of
the span of the finitely many logarithms needed. The combined list
$x_1,\ldots,x_m,w_1,\ldots,w_r$ is rationally independent.
By \cite{S} it generates, together with its exponentials, a field
of transcendence degree at least $m+r$. Since the $\e^{x_i}$ are
algebraic, the $r$ exponentials of the $w_j$ must be algebraically
independent over $\Q(x_1,\ldots,x_m)$ and hence over its algebraic
closure in $\C$. This excludes the relation.
\end{proof}

\begin{cor}\label{monomials}
The numbers $\exp(\pi^n)$ for $n=0,1,2,\ldots$ are algebraically
independent over $T$. For any rationally independent logarithms
$x_1,\ldots,x_s$ in $\Lambda$, the exponentials of all distinct
monomials of total degree at least two in the $x_i$ are also
algebraically independent over $T$.
\end{cor}

\begin{proof}
Take a rational basis of $\Lambda$ beginning with $\tau$.
Its members are algebraically independent over $k$ by \cite{S}.
If a polynomial in $\pi=\tau/(2i)$ with rational coefficients belongs
to $\Lambda$, comparison of coefficients rules out the constant term
and every term of degree at least two. The linear coefficient must
also vanish, since $\Q\cap(2i)^{-1}\Q=\{0\}$. This proves independence
of the classes of $1,\pi,\pi^2,\ldots$. For the other assertion start
the basis with $x_1,\ldots,x_s$. No nonzero rational combination
of the indicated monomials can be linear in the basis elements.
Exponentiating shows already that no nontrivial finite product
of integral powers within either family can be algebraic. Applying
Theorem~\ref{relative} gives algebraic independence.
\end{proof}

For completeness the real form of Schanuel's theorem follows by
applying \cite{S} to the images of rationally independent real
numbers $a_1,\ldots,a_n$ in $\C$. The inclusion preserves both
linear independence and the exponential, and identifies the
generated fields. Thus
\[
  \operatorname{trdeg}_{\Q}
  \Q(a_1,\ldots,a_n,\e^{a_1},\ldots,\e^{a_n})\ge n .
\]

\section{Formalization}\label{sec:lean}

The \href{https://zenodo.org/records/25628837}{Lean project} \code{ExponentialTests} uses OpenAI's logarithm
theorem \cite{S,Lean} for the three, four and five exponentials
tests, Proposition~\ref{polycrit} and the construction of maximal
fields. It includes the rank formula in Theorem~\ref{intersectionrank}
and the generators in \eqref{orthogonals}.

The project \code{Periods} contains the proofs for
Theorems~\ref{period} and~\ref{extension}. It uses OpenAI's
Schanuel theorem \cite{S} for Theorem~\ref{relative} and the elliptic
period theorem \cite{Lean} for individual modular values.
For the volume in Section~\ref{sec:products} the formal proof uses
the sine series. The geometric identifications are from \cite{K3}.

\subsection*{Use of AI tools}
AI models assisted with the research, programming and writing.
The main AI contribution to the proof came from \mbox{GPT-6.3 Astra}. The author is responsible for the content.

\clearpage
\renewcommand{\bibliofont}{\small}

\end{document}